\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\definecolor{rust}{HTML}{984727}
\definecolor{ink}{HTML}{153E58}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdfauthor={Calvin O'Dowd},pdftitle={Fox's bound can be tight for graph removal}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\pr}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\twr}{\operatorname{twr}}
\newcommand{\ls}{\log^*}
\title{Fox's bound can be tight for graph removal}
\author{Calvin O'Dowd}
\date{}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Fox's bound can be tight for graph removal\par}
\vspace{7pt}
{\large Calvin O'Dowd\par}
\end{center}
\begin{abstract}
Jacob Fox proved that a tower of twos of height $O_H(\log(1/\eps))$
suffices in the removal lemma for every fixed graph $H$. We show
that this order of tower height is necessary for the Wagner graph
$W$, the eight-cycle with opposite vertices joined. For every
sufficiently small $\eps>0$ we construct arbitrarily large graphs
on $n$ vertices in which destroying all copies of $W$ requires at
least $\eps n^2$ edge deletions, yet the number of copies is at most
$n^8$ divided by a tower of height $\Omega(\log(1/\eps))$.
The construction adapts Xiaolin Wang's recursive comparisons of
binary strings for induced removal to control the probability
that a random copy uses any given edge.
\end{abstract}

\section{Introduction}

How few copies of a fixed graph $H$ can there be in a graph that
is far from $H$-free? For a graph $H$ on $h$ vertices with at least
one edge, let $\delta_H(\eps)$ be the infimum of the number of
labelled copies of $H$ divided by $n^h$ over all $n$-vertex graphs,
with $n$ arbitrary, requiring at least $\eps n^2$ edge deletions
to become $H$-free. A labelled copy is an injective edge-preserving
map. All logarithms are binary. Write $\twr(t)$ for a tower of $t$
twos, with $\twr(0)=1$, and $\ls x$ for the number of logarithms
needed to reach a value at most one.

The graph removal lemma says that $\delta_H(\eps)>0$. The usual
proof via Szemer\'edi's regularity lemma bounds $1/\delta_H(\eps)$
by a tower whose height is polynomial in $1/\eps$. In 2011 Jacob
Fox \cite[Theorem~1]{Fox} gave a proof avoiding the regularity
lemma and reduced the height to
\begin{equation}\label{foxbound}
                \ls(1/\delta_H(\eps))=O_H(\log(1/\eps)).
\end{equation}
Can this logarithmic height be necessary for a single fixed graph?
We show that it can, even for a cubic graph on eight vertices.

\begin{theorem}\label{main}
Let $W$ be the Wagner graph, obtained from an eight-cycle by joining
each pair of opposite vertices. There is a constant $c>0$ such that,
for every sufficiently small $\eps>0$ and arbitrarily large $n$,
there is an $n$-vertex graph requiring at least $\eps n^2$ edge
deletions to become $W$-free and containing at most
\[
                  \frac{n^8}{\twr(\lfloor c\log(1/\eps)\rfloor)}
\]
labelled copies of $W$.
\end{theorem}

Combining Theorem~\ref{main} with Fox's bound \eqref{foxbound} gives
\[
     \boxed{\displaystyle \ls(1/\delta_W(\eps))=\Theta(\log(1/\eps)).}
\]

\paragraph{Which graphs need the full height?}
The triangle removal lemma grew out of the work of Ruzsa and
Szemer\'edi \cite{RS} on the $(6,3)$ problem. They used Behrend's
construction \cite{Behrend} to obtain a lower bound on
$1/\delta_{K_3}(\eps)$, which Alon \cite{Alon} extended to
$1/\delta_H(\eps)\ge 2^{\Omega_H(\log^2(1/\eps))}$ for every
nonbipartite $H$. In the other direction, Jie Ma and Shengjie Xie
\cite[Theorem~1.1]{MX} recently proved that
\[
                 1/\delta_{K_3}(\eps)\le 2^{\,2^{O(1/\eps)}} .
\]
Thus two graphs of chromatic number three can have very different
removal bounds. Indeed, the colours $1,2,1,2,3,1,2,3$ work around
the rim of $W$, and four consecutive rim edges together with an
opposite edge form a five-cycle.

\paragraph{Wang's construction for induced removal.}
In the induced problem one may add or delete edges, and either
operation can create new induced copies. Xiaolin Wang
\cite[Theorem~1]{Wang} determined the optimal order of the tower
height in this setting for a large class of graphs. For every
fixed $\Delta\ge2$ and every sufficiently large connected
triangle-free graph $H$ of maximum degree at most $\Delta$, Wang
proved that the height is $\Theta_H(1/\eps)$.

Our starting point is Wang's lower-bound construction
\cite[Sections~3--7]{Wang}. Wang assigns long binary strings to
vertices and forces equality of two strings through a sequence
of comparisons of shorter strings. We use this recursive idea
and adapt Wang's three-point interpolation procedure
\cite[Section~4.3]{Wang} to check calculations on the three
neighbours of a vertex of $W$.

\paragraph{The difficulty for ordinary removal.}
Deleting edges cannot create an ordinary copy. If even one
comparison forces every copy to use an edge from a small set,
deleting that set destroys all the copies. To rule this out,
we build a probability
distribution on copies in which \emph{each particular edge} is
used with small probability. A set of edges meeting every copy
must then be large.

We reduce a comparison of $2^k$ bits to comparisons of length
polynomial in $k$ by successive halvings. The entire reduction
increases the bound on each edge probability by only a constant
factor.
Paying a constant factor at each halving would give only a single
exponential. To pay once for all the halvings, we measure a squared
error. One part can be checked by shorter comparisons. The rest
is a sum of terms on edges. Most of these terms can be estimated
simultaneously. We collect the exceptional entries from all the
halvings and check them together.

\section{From comparisons to copies}\label{sec:reduction}

Label the positions of $W$ by $\mathbb Z/8\mathbb Z$. Think of
each position as holding a label. A \emph{record} is a list of
values, each computed at one position or on one edge from the
labels there. For example, on an edge we may record whether
a scalar product lies in a given interval. A \emph{comparison}
on a nonedge asks for equality of two binary strings, each
computed from the label at its own end. The difficulty is that
we cannot put the outcome of such a comparison in the record.

\subsection{How a record gives a graph}

Give each position $i$ a finite rational probability law $\mu_i$
on its labels. Under the \emph{reference law} the eight labels are
independent with these laws. Suppose a fixed record has reference
probability at most $\rho$. Suppose also that there is a joint
\emph{planted law} supported on this record with
\begin{equation}\label{edge}
   \pr_{\rm pl}(X_i=x,X_j=y)\le K\mu_i(x)\mu_j(y)
     \qquad(ij\in E(W))
\end{equation}
for every pair of labels. We claim that we can achieve copy
density at most $\rho$ and deletion distance at least $1/(64K)$.

Take eight parts of size $N$, any common multiple of the
denominators. Give $N\mu_i(x)$ vertices in part $i$ the label $x$.
Keep edges only between parts adjacent in $W$, and only when
the entries of the record on that edge and its endpoints match.
There are exactly $\rho' N^8$ choices of one vertex per part
satisfying the record, where $\rho'\le\rho$ is its reference
probability.

Every copy uses one vertex from each part. Indeed, projecting
a copy to its parts gives an endomorphism of $W$. Every two
incident edges of $W$ lie on a five-cycle made of four rim
edges and an opposite edge. As $W$ is triangle-free, a closed
walk of length five must be a five-cycle. Thus the endomorphism
is injective on each neighbourhood. All degrees are three, so
the image contains all neighbours of its vertices. Connectivity
makes it surjective, hence an automorphism.

It follows that there are at most $8!\rho N^8\le\rho(8N)^8$
labelled copies. Conversely, sample planted labels, then choose
a uniform representative independently in each part. For a fixed
host edge with labels $x,y$ in parts $i,j$, the chance of using it is
\[
  \frac{\pr_{\rm pl}(X_i=x,X_j=y)}
       {N\mu_i(x)\,N\mu_j(y)}\le \frac{K}{N^2}.
\]
A deletion set must meet this random copy with probability one.
The union bound gives the claimed $N^2/K$ deletions.

\subsection{The reduction we need}

At each stage the labels already present form the \emph{history}.
We may concatenate several comparisons on the same pair using
fixed lengths and zero padding. A batch adds data to the labels,
records some values and leaves shorter comparisons to be checked.
Only the raw data assigned to a position form part of its label.
A string computed there need not be sampled again. The record
is a list of tests and their values, never extra information
available to one of the positions.

\begin{lemma}[One batch]\label{batch}
There are absolute constants $a,C,K,L\ge1$ with the following
property for every sufficiently large $k$. Given one comparison
of fixed length at most $2^k$ on each nonedge of $W$, we can add fresh
labels, form a record and produce comparisons of length at most
$C(k+1)^a$ on each nonedge with the following properties.
\begin{enumerate}
\item The fresh labels have independent finite rational reference
laws fixed before the history is known. For every fixed history
with matching input strings, we can plant the fresh labels so that
the outputs agree. On every edge, conditional on that history,
the fresh pair probabilities satisfy \eqref{edge} with factor $K$
relative to the fresh reference laws.
\item At most $L$ records arise over all these plantings, including
all choices of matching inputs.
\item On arbitrary data, any such record and agreement of all
output comparisons force agreement of all input comparisons.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{main} assuming Lemma~\ref{batch}]
Choose a large power of two $m_0$ and set
\[
              m_{i+1}=2^{\lfloor m_i^{1/(2a)}\rfloor}.
\]
Then $C(1+\log m_{i+1})^a\le m_i$ and $m_{i+2}\ge 2^{m_i}$
for every $i\ge0$, by taking $m_0$ sufficiently large.

Start with a single comparison on the nonedge $02$, of length
$m_t$. Under the reference law the two strings are independent
and uniform. In the planting use the same uniform string at both
ends. This costs nothing on any edge, since no edge sees both
strings. Apply the lemma with starting lengths
$m_t,m_{t-1},\ldots,m_1$. Finally record the two ends of each
remaining comparison separately at their positions. These strings
have bounded length $m_0$.

Take independent reference laws across batches. In the planting,
sample each batch conditional on the entire history. For a fixed edge $ij$
let $a$ be a prescribed pair of old labels and $b$ a prescribed
pair of fresh labels, of fresh reference probability $\nu(b)$.
Summing over full histories $h$ restricting to $a$ gives
\[
 \pr_{\rm pl}(a,b)=
 \sum_{h:\,h|_{ij}=a}\pr_{\rm pl}(h)\pr_{\rm pl}(b\mid h)
 \le K\nu(b)\pr_{\rm pl}(a).
\]
Thus the factor on the full edge labels is at most $K^t$.
There are at most $L^t 2^{32m_0}$ records, counting both ends
of all sixteen final comparisons. Condition the planting on a
most likely record. This multiplies every probability by at most
$L^t 2^{32m_0}$, so the new factor is at most $D^t$ for a fixed
$D>1$ and $t\ge1$. The reference laws are unchanged.

Any tuple giving that record must have matching final strings.
Working backwards through the batches shows that the original two
strings agree. Thus the reference probability of the record is at
most $2^{-m_t}$. The graph just constructed has copy density at
most $2^{-m_t}$ and deletion distance at least $1/(64D^t)$.
Take $t=\lfloor\log(1/(64\eps))/\log D\rfloor$. Since
$m_t\ge\twr(\lfloor t/2\rfloor)$, this proves the theorem.
\end{proof}

\section{Comparing one symbol on a nonedge}\label{sec:theta}

We now prove the batch lemma. The first ingredient is an identity
that turns a comparison on a missing edge into a sum of squares
whose \emph{total} can be evaluated using actual edges.
The three paths needed for each comparison are shown below.

\begin{center}
\begin{minipage}{0.36\linewidth}\centering
\begin{tikzpicture}[scale=.90]
\foreach \i in {0,...,7}{
 \coordinate (z\i) at ({90-45*\i}:1.72);
}
\draw[ink!34,thick] (z1)--(z5)--(z4) (z5)--(z6) (z3)--(z7);
\draw[ink,very thick] (z0)--(z1)--(z2);
\draw[rust,very thick] (z0)--(z4)--(z3)--(z2);
\draw[TealBlue,very thick] (z0)--(z7)--(z6)--(z2);
\foreach \i in {0,...,7}{
 \node[circle,fill=white,draw=ink,minimum size=5.6mm,inner sep=0pt] at (z\i) {\small$\i$};
}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.60\linewidth}\small
\textbf{Comparisons in the Wagner graph.}
Any nonedge can be brought to $02$ or $03$ by a symmetry.
For $02$ the three coloured paths are
\[
        012,\qquad 0432,\qquad 0762.
\]
For $03$ use $043$, $073$ and $0123$.
Digits in these lists specify the successive vertices.
The intersections of the drawn diagonals are not vertices.
\end{minipage}
\end{center}

Take the three paths $P_1,P_2,P_3$ in the order displayed, with
endpoints $u,w$. They are internally disjoint and $P_3$ has
length three. Write $x,x'$ for the input symbols at $u,w$.
All symbols are integers in $\{0,\ldots,q-1\}$, where $q$ is a
large prime. We use these representatives even in calculations
that start in $\mathbb F_q$.

\begin{lemma}\label{paths}
Give each position on the paths a fresh symbol $Z_v$.
There is a fixed list $U$ of integer linear forms in these symbols
and $x,x'$ such that, for all sufficiently large primes $q$,
\begin{enumerate}
\item $U=0\bmod q$ implies $x=x'$.
\item For $x=x'$ we can plant a solution in which the $Z$'s
at any two distinct positions are independent uniform.
\item Over the integers, $\norm U^2$ is a sum of terms on edges.
Each term has planted expectation of the form $\alpha+\beta x^2$
for constants independent of the common input.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $D=Z_w-Z_u$. Orient $P_1,P_2$ from $u$ to $w$.
Give the two edges of $P_1$ lengths $1/2,1/2$. On $P_2$ use
thirds if there are three edges, and lengths $1/3,2/3$ otherwise.
Modify the successive differences of the $Z$'s by adding $x$
to the first and subtracting $x'$ from the last on $P_1$,
and using the opposite changes on $P_2$. The modified differences
$d_e$ have totals $D+(x-x')$ and $D-(x-x')$.

For a list of differences $d_i$ with lengths $l_i$ of total $L$
write
\[
 V=\sum_i\frac{d_i^2}{l_i}-\frac{(\sum_i d_i)^2}{L}
    =\frac1L\sum_{i<j} l_i l_j
                      \left(\frac{d_i}{l_i}-\frac{d_j}{l_j}\right)^2 .
\]
Thus $V$ measures the failure of the slopes to agree. Adding
the first two variances gives
\[
 V_1+V_2+2(x-x')^2
       =\sum_{e\in P_1\cup P_2}\frac{d_e^2}{l_e}-2D^2 .
\]
The only term on the right that we cannot read on an edge is
$-2D^2$. To cancel it, write $P_3=uabw$ and take a third variance
on the walk $u,w,b,a$. Give the fictitious first step length
$1/2$ and the other two length one. This gives
\[
 V_3=2D^2+(Z_b-Z_w)^2+(Z_a-Z_b)^2-\tfrac25(Z_a-Z_u)^2.
\]
The last square lies on the actual edge $ua$. Hence
\begin{equation}\label{var}
 V_1+V_2+V_3+2(x-x')^2
 =\sum_{e\in P_1\cup P_2}\frac{d_e^2}{l_e}
 +(Z_b-Z_w)^2+(Z_a-Z_b)^2-\tfrac25(Z_a-Z_u)^2 .
\end{equation}
For clarity we specify the list $U$ exactly. Multiply
\eqref{var} by ten and repeat each form according to the
coefficient of its square. On each path number the modified
differences afresh, and put $p=Z_b-Z_w$, $r=Z_a-Z_b$. The
forms and multiplicities are
\[
\begin{array}{c|c|c}
\text{source}&\text{forms}&\text{multiplicities}\\ \hline
 V_1&d_1-d_2&10\\
 V_2\ \text{(two edges)}&2d_1-d_2&5\\
 V_2\ \text{(three edges)}&d_i-d_j\ (i<j)&10\ \text{each}\\
 V_3&2D-p,\ 2D-r,\ p-r&2,\ 2,\ 4\\
 2(x-x')^2&x-x'&20
\end{array}
\]
Use just the applicable row for $V_2$. Thus $\norm U^2$ is
ten times the right side of \eqref{var}, and the last row
forces equality of the two input symbols modulo $q$.

For equal inputs take $Z_u,Z_w$ independent uniform in $\mathbb F_q$.
Set each modified difference on $P_1,P_2$ to $l_e D$ and both
actual differences on the walk $u,w,b,a$ to $2D$. The slopes in
each list now agree modulo $q$. Each symbol has the form
$Z_u+tD$ plus a fixed translate. The parameters $t$ are $0,1$
at the endpoints, $1/2$ on the first path, $1/3$ and possibly
$2/3$ on the second, and $3,5$ at $b,a$. They are distinct
modulo every sufficiently large prime. Indeed, the map from
$(Z_u,D)$ to any pair has determinant $t'-t\ne0$ in the field.
Thus the pair is uniform for every fixed common input, including
when the two positions lie on different paths.

Finally the difference of two independent uniform integer
representatives has mean zero and second moment $(q^2-1)/6$. Each
modified difference adds at most one of $x,-x$ to such a
difference. Expanding its square gives the asserted expectation.
\end{proof}

The equations are solved modulo $q$ to control the edge laws, but
the identity is used over the integers. Thus a planted solution has
$U=q\sigma$ for a vector $\sigma$ of bounded integers. We next
explain how different positions can hold pieces of these integers
without revealing their values.

\section{Splitting a sign among three neighbours}\label{sec:sign}

Every position $v$ has three neighbours
$N(v)=\{v-1,v+1,v+4\}$, pairwise nonadjacent. To make a scalar
product with a vector at $v$ visible on edges, we will split
the other vector among these three neighbours. It suffices to
split signs, since twice any integer of absolute value at most
$B$ is a sum of $2B$ signs.

If random variables $H_0,H_1,H_2$ sum to a prescribed sign $\sigma$,
can the law of each $H_i$ be independent of $\sigma$? Taking expectations
rules this out when the variables are integrable.

\begin{lemma}\label{share}
For either $\sigma\in\{-1,1\}$ there is a triple summing to $\sigma$
such that each summand has the same symmetric law for either input.
The law satisfies
\[
  \pr(H_i=0)=\tfrac13,\qquad
  \pr(H_i=2^m-1)=\pr(H_i=-(2^m-1))=2^{-m}/3
          \quad(m\ge1).
\]
\end{lemma}
\begin{proof}
Put $a_m=2^m-1$, choose $n\ge0$ with probability $2^{-n-1}$, and
choose $j$ uniformly from $\{0,1,2\}$ independently. Put
\[
 H_j=\sigma a_{n+1},\qquad H_r=-\sigma a_n\quad(r\ne j).
\]
The identity $a_{n+1}-2a_n=1$ gives the sum. At a fixed position the
events of being the large term at level $m-1$ and a small term at
level $m$ have the same probability $2^{-m}/3$.
\end{proof}

\subsection{How to check the decomposition on three positions}

We would like the three positions to hold enough information to check
the sum without any one position learning the sign. Call the three neighbours $A,B,C$. The next construction
hides the sign with a random bit. It also lets us locate
each large summand at two positions, which will matter when
we read the corresponding entry at $v$.

\begin{lemma}\label{flag}
Given a sign $\sigma$, we can generate data at $A,B,C$, each with a
law independent of $\sigma$, and integers $R_A,R_B,R_C$ computed
locally, with the following properties.
\begin{enumerate}
\item Three comparisons hold and $R_A+R_B+R_C=\sigma$.
On arbitrary data passing the comparisons the sum is in $\{-1,1\}$.
\item Each $R$ has a symmetric law with
$\pr(|R|>x)\le C_0/x$ for $x\ge1$, for an absolute $C_0$.
The local data and comparison strings have encodings of length
$O(1+n)$, where $n$ has law $\pr(n=t)=2^{-t-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Index the three summands cyclically by $0,1,2$.
Choose $i$ uniformly modulo three and a fair bit $e$, independently.
Put $j=i+e\pmod 3$ and $\tau=(-1)^e\sigma$. Apply
Lemma~\ref{share} to $\tau$, writing $F$ for the full data consisting
of $\tau$, the level $n$ and the index of the large term. These
determine $H_0,H_1,H_2$. Distribute the data as follows.
\[
\begin{array}{c|ccc}
 & A & B & C\\ \hline
\text{data} & (i,e,H_i) & (i,F) & (j,F)
\end{array}
\]
At $A$ the conditional law of $H_i$ given $i,e$ does not depend on
$\sigma$. At $B$ and $C$ the sign $\tau$ is fair even given the
local index, since each of $i,j$ is independent of $e$. The
level and the large index are sampled independently of these
choices. This proves independence of the input sign for the
\emph{whole local label}, including the indices. In particular
$A$ is never given $n$. Knowing $n$ and $H_i$ together could
reveal which sign was shared.

Compare $(i,H_i)$ across $AB$, $j$ across $AC$, and $F$ across $BC$.
To see how to read the sum locally, put $u_i=\tau-3H_i$.
As $\sum_i u_i=0$, the three equations
\[
                c_{i+1}-c_i=-2u_i,\qquad c_0=0
\]
are consistent. Use the local integers
\[
           R_A=(-1)^e 3H_i,\qquad R_B=u_i-c_i,\qquad R_C=c_j .
\]
When $j=i$ the sum is $3H_i+u_i=\tau$. When $j=i+1$ it is
$-3H_i-u_i=-\tau$. Thus in both cases the sum is $\sigma$.
The comparisons guarantee this calculation on arbitrary
matching data. The laws are symmetric by the symmetry of $H_i$ at
$A$ and the fair sign $\tau$ at $B,C$. Each absolute value is at
most a constant times $2^n$. Unary encoding of the level, or of the
exponent of $|H_i|=2^m-1$ at $A$, proves the length assertion.
\end{proof}

\subsection{Which large entries can we find twice?}

At $A$ put $L_A=2^m$, where $|H_i|=2^m-1$, and at $B,C$ put
$L_B=L_C=2^{n+1}$. These scales have three useful properties.
\begin{enumerate}
\item Each is locally known at its own position. In a planted
splitting, $B$ can also compute $L_A$ from $(i,F)$, and $B,C$
both know $2^{n+1}$.
\item For each $u\in\{A,B,C\}$ we have $|R_u|\le C_0 L_u$ and
$\pr(L_u>x)\le C_0/x$ for $x>0$, increasing $C_0$ if necessary.
\item Even conditional on $L_u$, the law of $R_u$ is symmetric.
This follows at $A$ from the symmetry at each magnitude, and at
$B,C$ from the fair sign $\tau$ given the local index and $n$.
\end{enumerate}
Consequently, for any cutoff $T>0$,
\begin{equation}\label{trunc}
       \EE\big[R_u\one_{L_u\le T}\big]=0,\qquad
       \EE\big[R_u^2\one_{L_u\le T}\big]=O(T).
\end{equation}
The second estimate follows by integrating $2x\pr(L_u>x)$ up to $T$.

In particular, for a word of $D$ such summands, cutting off at scale
$T$ leaves only $O(D/T)$ exceptional entries in expectation.
The price for making this list short is the variance $O(T)$ per
coordinate on the rest of the word. We shall balance these two
bounds in Section~\ref{sec:check}.

\section{Checking calculations by comparisons}\label{sec:answer}

We will need to check arithmetic on data held at several
positions. The cost of a calculation is the length of the
comparisons it produces. Evaluating a function at a single
position or edge is free.

\subsection{Checking a circuit on an independent triple}

\begin{lemma}\label{compute}
Suppose the three positions in $N(v)$ hold binary strings and a Boolean circuit of
size $m$ on at most $m$ input bits is required to give one. One
comparison of length $O(m)$ per pair suffices, using extra data
at the three positions. Thus agreement of all three comparisons
on arbitrary inputs and extra data forces acceptance. For every fixed accepting input there is
a joint law under which the comparisons pass and the extra
data at each position separately are uniform.
\end{lemma}

\begin{proof}
We adapt Wang's three-point interpolation argument
\cite[Section~4.3]{Wang}, based on the method of Ben-Or, Goldwasser
and Wigderson \cite{BGW}. Here the three positions themselves
supply the inputs. Over $\mathbb F_4$
we can write AND as $xy$ and NOT as $1+x$. Assign the three
nonzero field elements $\alpha_j$ to the three positions. Each wire of value $b$ is represented
by the three evaluations of a linear polynomial with constant
term $b$. For an input bit the holder chooses a fresh uniform slope
$r$ and sends $b+\alpha_j r$ to $j$, using its own term locally.
Additions and constants are local.

For multiplication let $u_i,v_i$ be the evaluations of the two inputs.
Choose interpolation weights $\lambda_i$ at zero for polynomials of
degree at most two on the three points. Position $i$ chooses a fresh
uniform slope $r_i$ and sends
\[
              \lambda_i u_i v_i+\alpha_j r_i
\]
to each other $j$, computing its own term locally. Each recipient
sums its three terms. The resulting linear polynomial has the correct
constant term by interpolation.

At each position the extra data consist of its own slopes and
all incoming symbols from other positions. Outgoing symbols are
computed locally. For fixed inputs these extra data are uniform, since at
each step the incoming symbols use independent fresh slopes from
the other senders with nonzero coefficients, even given the earlier
steps and the recipient's own fresh slope.

Compare the lists of messages sent and received between each pair,
combining the two directions in a prescribed order. On each pair
of positions append $(w_j-1)/\alpha_j$ at end $j$, where $w_j$
is its final evaluation. Agreement of the message lists forces an
actual calculation by induction over the gates. The appended entries
agree precisely when the answer is one.
\end{proof}

\subsection{Passing from one neighbourhood to another}

The triples $N(i)$ and $N(i+3)$ share $i-1$ and $i+4$. Since
$3$ is coprime to $8$, we can visit all the neighbourhoods
in the order
\[
              N(0),N(3),N(6),N(1),N(4),N(7),N(2),N(5).
\]
The two positions in an overlap are nonadjacent. This lets
us pass a bit through the overlap while hiding it from each
of the two positions separately.

\begin{lemma}\label{transfer}
Suppose binary strings are given at any of the eight positions, and a Boolean circuit of size at most $m$ on at most
$m$ such bits must give one. This can be checked by comparisons of
length $O(m)$ per nonedge. Agreement forces acceptance on
arbitrary data. For fixed accepting inputs one can plant the
extra data so every edge sees a product of fixed uniform laws,
even conditional on all the inputs.
\end{lemma}
\begin{proof}
Use the order of the eight neighbourhoods just given, with
$N(0)$ as the root. To send a bit from a
triple containing its holder towards the root, put two bits on
the two positions of every successive overlap. They are a fresh
uniform bit and its sum with the original bit modulo two. In the
first triple check that the sum of the two bits is the intended
bit. In each intermediate triple check that the two sums agree.
The root uses the final sum in place of the input. All these are
ordinary Boolean calculations inside triples, so run
Lemma~\ref{compute} separately at each triple, including at the
root to check the circuit. Inputs already at the root need no
transmission. Each pair of bits on an overlap lies on a nonedge.
Use a separate fresh bit for every occurrence of every overlap,
even on successive steps sending the same bit. Given the original
inputs, all the transmission bits visible on a fixed edge are
therefore independent fair bits. Now condition on \emph{all}
transmission bits. The calculations in the triples use independent
randomness and the edge sees at most one participant in each.
By Lemma~\ref{compute} its new data have a fixed uniform law
independent of the conditioning. Averaging proves the joint
assertion, even when both endpoints participate in different
calculations. Each input passes through at most seven overlaps.
\end{proof}

In particular the entire calculation may concern different
splittings of a common sign at different triples. At any one
triple it only takes the bit $e$ and the sign $\tau$ of
Lemma~\ref{flag} to read the claimed sign $(-1)^e\tau$.

\subsection{Two edges reading the same answer}

Suppose two positions in $N(v)$ hold a common list of addresses
$a$ and $v$ holds a word $X$. We want the circuit to be able
to use the $m$-bit answer $b=b(a,X)$, where evaluating $b$ on an
edge is unrestricted. In particular $X$ can be much longer than $m$.
The two holders compute their addresses locally. We compare these
lists as part of the output comparisons. Fix $m\ge1$ in advance,
padding even an empty answer to this length.

Fix a systematic binary linear code of length $N=16m$ and minimum
distance at least $N/8$. Such a code exists by appending $15m$
random linear forms to the $m$ bits. For each nonzero input the
probability of at most $2m$ ones among these forms is at most
$\exp(-2(7.5m-2m)^2/(15m))<2^{-m}$ by Hoeffding's inequality.
Map the code bits to signs, writing $E(b)$ for the resulting word.
Membership, including the recovery of the original bits, can be
checked by a circuit of size $O(m^2)$.

We use a different way of splitting signs here. We have only two
holders, but we can afford a polynomial number of bits for their
extra data, and a bounded change of probabilities.

\begin{lemma}\label{gaussian}
For each sign word $z\in\{-1,1\}^N$, $N\ge2$, we can sample
$G_1,G_2\in\mathbb Z^N$ with $G_1+G_2=z$ such that
\[
          |\ip z{G_i}|\le C_1 N \qquad (i=1,2).
\]
The individual point probabilities are at most $C_1$ times those
of a common rational reference law on $[-N-1,N+1]^N\cap\mathbb Z^N$
independent of $z$, with $C_1$ absolute.
\end{lemma}
\begin{proof}
Put $\gamma=1-1/N$ and $Z_b=\sum_{j=-b}^b\gamma^{j^2}$.
Use independent coordinates of mass $\gamma^{j^2}/Z_b$ for
$|j|\le b$, with $b=N+1$ for the reference law and $b=N$ for
the initial sampling of $G_1$. Each coordinate is centred with
second moment $O(N)$. Indeed $Z_N\gg\sqrt N$ by the terms
$|j|\le\sqrt N$ and $\sum_j j^2 e^{-j^2/N}=O(N^{3/2})$.
Condition on $|\ip z{G_1}|\le B N$, an event of probability at
least $1/2$ for a large constant $B$ by Chebyshev, and set
$G_2=z-G_1$.

The normalization ratio $(Z_{N+1}/Z_N)^N$ is bounded since
$Z_{N+1}-Z_N\le2e^{-N}$. This proves the pointwise estimate for
$G_1$. For $G_2$ use also
the unique preimage $G_1=z-G_2$. Writing $\nu$ for the reference
law, at every attainable $g$ we have
\[
 \frac{\pr(G_2=g)}{\nu(g)}
 \le 2\left(\frac{Z_{N+1}}{Z_N}\right)^N
       \gamma^{\norm{z-g}^2-\norm g^2}
 \le 2\left(\frac{Z_{N+1}}{Z_N}\right)^N
       \gamma^{-(1+2B)N}=O(1).
\]
Indeed $\norm{G_2}^2-\norm{G_1}^2=N-2\ip z{G_1}$ and
$\gamma^N\ge1/4$. Also $\ip z{G_2}=N-\ip z{G_1}$.
\end{proof}

Use the lemma with $z=E(b)$. Give the two holders $G_1,G_2$
respectively. An application of Lemma~\ref{transfer} checks that
$G_1+G_2$ is a sign word belonging to the code, and uses the
decoded word as the claimed answer. With $a_i$ the address list
of holder $i$, record on its edge to $X$ the integer
\begin{equation}\label{queryrecord}
             \left\lfloor \frac{64}{N}
                 \ip{E(b(a_i,X))}{G_i}\right\rfloor .
\end{equation}

\begin{lemma}\label{answer}
The pair of records has a bounded number of possible planted
values. In any tuple matching an attained pair of records and
passing the list and circuit comparisons, the claimed answer is
the true answer.
\end{lemma}
\begin{proof}
The first assertion follows from Lemma~\ref{gaussian}. In a planted
tuple the two unrounded scalar products sum to $N$. In any matching
tuple their sum is more than $N-2N/64$. Since the lists agree,
this sum is the scalar product of the true and claimed codewords.
Distinct codewords have scalar product at most $N-2(N/8)$.
\end{proof}

The circuit needs just the two summands to check the code.
Each entry uses $O(\log N)$ bits. The long word $X$ is read
only on the two edges. In contrast with Lemma~\ref{flag}, this
procedure costs a bounded factor in probabilities each time we
use it. We will therefore combine the requests from many layers.

\section{Paying once for all the halvings}\label{sec:check}

We finish the proof of Lemma~\ref{batch}. A batch starts at
$d=2^k$ and uses layers of sizes
\[
                        2^k,\ 2^{k-1},\ \ldots,\ d_0 ,
\]
where $d_0$ is a sufficiently large fixed power of two. At each
layer we pass comparisons to the next layer of half the size.
We also set aside a short list of exceptional entries. The
comparisons needed to check all these lists together will be the
output of the batch.

\subsection{The error to be measured}

At size $d$ take one pair of input strings on each of the
sixteen nonedges, padding unused strings by zeros. At both ends
use the same injective encoding into words of length $d$ over
$\{0,\ldots,q-1\}$ with Hamming distance at least $d/4$ and a
common squared norm. We check the required code size below.
Apply Lemma~\ref{paths} in each coordinate on each nonedge,
using independent fresh randomness for all these applications
when the inputs match.

Stack the resulting forms in one vector $U$ of dimension $D=bd$
with $b=8(43+68)=888$, since there are eight nonedges of
each type. Collecting the contributions at each position gives
\[
                         U=\sum_{v\in V(W)}F_v .
\]
Here $F_v$ consists of the terms in each linear form involving
the symbols and encoded inputs held at $v$. It is computed
there alone. All entries of $U$ and $F_v$ have absolute value
at most $Bq$ with $B=10$, since each form in the table has
sum of absolute coefficients at most nine. At the last layer $d_0$ we simply record
the eight vectors $F_v$. This costs a bounded number of possible
records and forces $U=0\bmod q$ there.

Consider any earlier layer. In the planting $U=q\sigma$, so
each entry of $2\sigma$ is a sum of $2B$ signs. For an entry $s$ of $\sigma$ take $B+s$ plus signs followed by
$B-s$ minus signs. Use this same choice for all eight splittings
of the entry. The signs themselves are used only by the sampler. For each $v$
split every sign on the three positions of its neighbourhood
$N(v)$ by Lemma~\ref{flag}. Use independent splittings over all
$v$, sign indices and coordinates. Write $R_{v,i}$ for the
resulting vectors of summands, with $i$ specifying a sign index
and one of the three holders. In the planting
\[
            \sum_i R_{v,i}=S\quad\text{for all }v,
                  \qquad S=2\sigma .
\]

We will force the sums to have a common value $S$ before we
know that it has anything to do with $U$. Once the sums agree,
\begin{equation}\label{error}
 \norm{2U-qS}^2
  =\underbrace{4\norm U^2}_{A}
    +\underbrace{q^2\norm S^2}_{Q}
    -2\underbrace{\left(2q\sum_{v,i}\ip{F_v}{R_{v,i}}\right)}_{H}.
\end{equation}
By Lemma~\ref{paths}, $A$ is a sum of terms on edges. Each
scalar product in $H$ is also on an edge, because its two
factors are at $v$ and a neighbour of $v$. The term $Q$ uses
only the signs.

The point of \eqref{error} is that in the planting
\[
                             A=Q=H .
\]
We will check all three quantities against a single fixed
number $a_d$, the expectation of $A$ under the unrestricted
path sampling given the matching inputs of the layer. This number is independent of those inputs
by Lemma~\ref{paths} and the common squared norm of the codewords.
Put $\Delta_d=d/100$.

\subsection{What goes to the next layer?}

Pass down the three comparisons of Lemma~\ref{flag} for every
splitting. Also use Lemma~\ref{transfer} to check the following two conditions.
\begin{enumerate}
\item The signs read as $(-1)^e\tau$ agree across the eight
neighbourhoods for each sign index and coordinate.
\item The sum $S$ of the signs in one neighbourhood satisfies
\[
                            |Q-a_d|\le\Delta_d .
\]
\end{enumerate}
The circuit contributes only its comparisons to the next layer.
When they and the splitting comparisons hold, the common sum in
\eqref{error} exists and the displayed bound is valid.

The circuit has size $O(d)$ independently of $q$. Indeed, it
reads just two bits per sign from each splitting. To compute
$\norm S^2$, square the bounded coordinate sums and add them by
a balanced tree with $O(D/2^j)$ additions of $O(j+1)$ bits at
height $j$. For the final test, precompute the interval of
allowed integer values of $\norm S^2$ inside $[0,4B^2D]$.
No arithmetic with the large prime is needed in this circuit.

We require the sum of the $D$ geometric levels $n_t$ in each
splitting of a sign vector to be at most $J_0D$, and the sum of
the corresponding exponents $m_t$ at the first holder to be at
most $(J_0+1)D$. These are local restrictions. We always check
syntax, length bounds and padding at the position concerned.
Use self-delimiting encodings before padding to prescribed lengths.
On malformed data use default values and record a failed test.
All such tests put only fixed pass bits in the planted record.

By the unary encodings of Section~\ref{sec:sign}, the entire
string passed down on each nonedge has length at most $a_0d$
for a constant $a_0\ge1$ independent of $q$. Thus a code at
size $d$ need only accommodate $2^{2a_0d}$ words, including
the inputs from size $2d$. Greedy selection gives at least
$q^d/(2^dq^{d/4})$ words at distance $d/4$. Retaining a most
common squared norm loses a factor at most $1+dq^2$. We choose
$J_0$ first, then a prime $q$ large enough for Lemma~\ref{paths}
and $\tfrac34\log q-1>2a_0$. Finally choose $d_0$ large enough
to absorb the factor $1+dq^2$ for all $d\ge d_0$. This order
of choices is the reason for keeping the circuit size independent
of the alphabet.

\subsection{Which entries must be read exactly?}

Write $\ell=k+1$. For each layer $d>d_0$ set
\[
                        T_d=\frac{d}{B_0\ell^2}.
\]
In each scalar product of $H$, separate the entries with local
scale $L\le T_d$ from those with $L>T_d$, using the scales
in Section~\ref{sec:sign}. Write $H=H_{\rm small}+H_{\rm large}$
with the factor $2q$ included in each term. Group the terms of $A$ by nonedge and by summand
on the right of \eqref{var}, summing over the $d$ coordinates
and including the factor $40$. There are at most $16\cdot 8$
such sums and $8\cdot 2B\cdot 3$ scalar products in $H$. Thus
$M=480$ bounds both counts.

Fix any matching input history. At a layer sample all path
symbols, then all splittings, using the full infinite laws.
Test the restrictions below and stop with failure if a test
fails. On success at this layer the circuit for $Q$ accepts,
so we can plant its data and continue. At $d_0$ only the path
sampling is needed. We estimate failure conditional on reaching
a layer and on the full preceding history, always \emph{before}
imposing any restriction at the current layer.
\begin{enumerate}
\item Impose the level and exponent sum bounds above. For
$\theta=3/2$ we have $\EE\theta^{n_t}=2$, so the probability
that a level sum exceeds $J_0D$ is at most $(2\theta^{-J_0})^D$.
Also require $n_t\le J_1\ell$ and $m_t\le J_1\ell+1$.
There are $O(2^k)$ geometric variables in total and $m_t\le n_t+1$
in a planting. Taking $J_0,J_1$ sufficiently large makes the
combined failure probability less than $1/8$.
\item Require each edge term of $A$ to be within $\Delta_d/M$
of its fixed expectation. Each term has conditional variance
$O_q(d)$ by independence across coordinates. Chebyshev's
inequality and summation of $1/d$ over the dyadic sizes $d>d_0$
give failure probability below $1/8$ for large $d_0$.
This ensures $|A-a_d|\le\Delta_d$. In the planting it also
ensures the test on $Q$ passes.
\item Require each small scalar product, including its factor
$2q$, to have absolute value at most $\Delta_d/M$.
Given the words used to form $U$, the summands of any single
such product are independent across coordinates. By
\eqref{trunc} they are centred and the variance of the product
is $O_q(dT_d)$. Chebyshev's inequality gives failure probability
$O_q(1/(B_0\ell^2))$ per product. There are at most $M\ell$
of them. Fix $B_0$ large enough to give a total below $1/8$.
Thus $|H_{\rm small}|\le\Delta_d$.
\item For each vector of summands the expected number of large
entries at any reached layer is $O(D/T_d)=O(B_0\ell^2)$.
Concatenate their addresses $(d,t)$ in a fixed order across
the batch. Count zero entries after stopping. By averaging the
conditional estimates, the expected total per list is
$O(B_0\ell^3)$. There are a fixed number of lists. Markov's
inequality lets us cap each at $J_2\ell^3$ entries with total
failure probability less than $1/8$, for $J_2$ large enough.
\end{enumerate}
Thus the probability of completing the layers is at least $1/2$.
We condition once on this event, for the entire batch. In particular
we never sample a level from a truncated geometric distribution.

\subsection{What goes to the next batch?}

What remains is to check
\begin{equation}\label{big}
                        |H_{\rm large}-a_d|\le 2\Delta_d
                            \qquad(d>d_0).
\end{equation}
This holds in the planting because $H=A$ and the small products
have been bounded. The large coefficients are known to their
holders. Only the corresponding entries of $F_v$ are missing.

For each $v$ and each sign index, keep the same roles $A',B',C'$
on $N(v)$ through all layers. The scales in Section~\ref{sec:sign}
give two lists.
\[
\begin{array}{c|c|c}
\text{large if}&\text{holders of the list}&
                         \text{holders of the coefficients}\\ \hline
 2^{m_t}>T_d & A',B' & A'\\
 2^{n_t+1}>T_d & B',C' & B',C'
\end{array}
\]
In the planting $B'$ can compute $m_t$ from $(i,F)$, since
these determine $H_i$ at $A'$. Compare the two versions of each
list directly as output comparisons. In particular these
comparisons will be available even before we know that the
splitting comparisons passed down the layers hold.

For each row, even when its list is empty, request from $v$
the short word of entries
$F_v^{(d)}(t)$ at the listed addresses, with fixed padding.
Use the two edges from the holders to $v$ as in
Section~\ref{sec:answer}, recording the two rounded products.
There are a bounded number of requests, since a single request
covers all layers for that row. Use independent random choices
for different requests. Use Lemma~\ref{transfer} for
one circuit that checks all the answer codes, decodes the
answers, forms the large products from the actual local
coefficients and checks \eqref{big} separately at each layer.
Each holder supplies its addresses and coefficients directly
as functions of its own splitting data. The circuit uses the
addresses to assign the products to layers. Its comparisons,
together with the list comparisons, are the output of the batch.

Every address and coefficient has $O_q(\ell)$ bits by the
individual level bounds. There are $O(\ell^3)$ entries per
list, and the number of lists is constant. The circuit has size
polynomial in $\ell$, by ordinary binary arithmetic and the
polynomial size of the code tests. The numbers $a_d$ are fixed
rationals with denominators bounded in terms of $q$, by
\eqref{var}. Thus the output lengths are polynomial in $\ell$.

\subsection{Why the checks suffice}

Take any tuple giving an attained record and matching outputs.
The two copies of each address list agree. Hence
Lemma~\ref{answer} forces the decoded answers to be correct.
The circuit uses the very entries selected locally by each
coefficient holder, so \eqref{big} holds for the actual large
products at every layer. This argument uses no intermediate
comparison.

The recorded vectors at $d_0$ force its modular equations and
therefore its input comparisons. Now suppose that the
comparisons passed from size $d$ to size $d/2$ hold. The common
sum $S$ and the bound on $Q$ are then valid at size $d$.
The edge tests give $|A-a_d|\le\Delta_d$ and
$|H_{\rm small}|\le\Delta_d$. By \eqref{big},
$|H-a_d|\le3\Delta_d$. Substitution in \eqref{error} gives
\[
             \norm{2U-qS}^2\le 8\Delta_d<d/8 .
\]
As $q$ is odd, each failed modular equation contributes at least
one to this squared norm. If two input codewords differed, at
least $d/4$ coordinates would differ, each forcing a failed
equation by Lemma~\ref{paths}. This contradiction proves that
the input strings agree. Induction back to size $2^k$ proves
the required implication.

\subsection{The probability on each edge}

Fix a matching history at the start of the batch and an arbitrary
edge $ij$. We check the probability of \emph{every pair of complete
fresh labels} at $i,j$. There are three steps.

\paragraph{Before conditioning.}
For the layers, use the following preliminary reference laws,
independent over positions and over all separate random choices.
Use uniform symbols for the paths, the individual laws in
Lemma~\ref{flag} for the local data of each splitting, and uniform
bits and field elements for the transmissions and circuits.
These laws depend on the prescribed sizes alone. For now the
splitting data have countably many possible values.

Expose the raw data in the order in which the sampler draws them.
Given any full past still in play, the next pair of data on $ij$
has exactly the corresponding reference law before any new test.
Indeed, for a path calculation this is Lemma~\ref{paths}, using
its one-position marginal if only one endpoint participates.
For a splitting, the sign may depend on all preceding path words,
but the edge meets its independent triple in at most one position.
Lemma~\ref{flag} gives that position's entire reference law for
either sign. For the circuit data use Lemma~\ref{transfer}, with
the actual inputs fixed. No independence of the two ends of a
\emph{comparison} is required.

Here is why stopping causes no loss. Let $p_s(a)$ be the probability
of reaching the end of step $s$ without failure with prescribed
edge data $a$ so far. If $b$ denotes the next pair of data and
$\nu_{s+1}$ its reference law, then
\[
           p_{s+1}(a,b)\le p_s(a)\,\nu_{s+1}(b).
\]
To see this, sum over all surviving full pasts giving $a$ and
drop the new tests in each summand. We keep the original masses
of surviving pasts throughout. Induction therefore bounds the
mass of each successful pair by the product of the preliminary
reference laws at $i,j$.

\paragraph{Finite labels.}
At each position separately restrict its preliminary law to the
local level, exponent and list bounds and normalize. These bounds
depend only on its splitting data, and every successful sample
satisfies them. Each retained point mass can only increase.
The resulting laws $\mu_i^0$ are finite and rational by the
explicit masses in Section~\ref{sec:sign}. If $\mathcal S$ denotes
completion of the layers and $Y_i$ the layer data at $i$, we obtain
\[
  \pr(Y_i=y,Y_j=y'\mid\mathcal S)
  \le \frac{\mu_i^0(y)\mu_j^0(y')}{\pr(\mathcal S)}
  \le 2\mu_i^0(y)\mu_j^0(y').
\]
This distinction matters even for one sign. If one first imposed
$n\le r$ in Lemma~\ref{share}, the value of magnitude $2^{r+1}-1$
could only be the large term, and its sign would reveal the input.

\paragraph{Short answers and records.}
Append independent reference data from Lemma~\ref{gaussian} at the
two holders of each request. Given the completed layers, all true
answers are fixed. Our edge sees at most one holder per request,
so the pointwise loss for $R$ requests is at most $C_1^R$.
The final circuit accepts the planted data and adds uniform
reference data on the edge by Lemma~\ref{transfer}. Averaging
these conditional bounds as before gives
\[
                     K=2C_1^R,\qquad R=8\cdot 2B\cdot 2=320 .
\]
In particular $R$ counts two lists per sign and neighbourhood
for the whole batch, independently of $k$.

The only varying record entries are the eight bounded vectors
at $d_0$ and the $2R$ rounded products in \eqref{queryrecord},
each of absolute value at most $64C_1+1$. All other entries
are fixed pass bits. Hence $L$ is independent of the history.
This proves Lemma~\ref{batch} and Theorem~\ref{main}.\hfill$\square$

\section{Concluding remarks}

\paragraph{When is Fox's bound tight?}
We describe two conditions on the core of a graph $H$ under
which the lower bound of Theorem~\ref{main} extends to $H$.
In both cases Fox's theorem \cite[Theorem~1]{Fox} gives the
matching upper bound on the tower height.

Write $F$ for the core of $H$, a smallest subgraph to which
$H$ maps homomorphically. Every endomorphism of $F$ is an
automorphism by minimality, so the map $H\to F$ can be chosen
to fix $F$. It is enough for $F$ to contain an \emph{induced}
copy of $W$. Use one part per vertex of $F$, with constant labels
off $W$ and complete bipartite graphs on the remaining edges of
$F$. A copy of $H$ restricts to a copy of $F$, whose projection
permutes the parts by an automorphism. It therefore supplies a
transversal copy on the eight designated parts. The normalized
copy count increases by at most a constant depending on $H$.

For the deletion bound, sample the planted labels and use the map
$H\to F$. Within each part divide the representatives of each
label equally among the vertices mapping there, taking the part
size sufficiently divisible. Choose a representative independently
in each assigned set. This gives an injective copy. On edges leaving
$W$ use the one-position bound obtained by summing \eqref{edge}
over the other end of any incident edge of $W$. Thus the bound
on the probability of using any host edge changes by at most
a factor $|E(H)|\,|V(H)|^2$ for the same part size.
In particular, Fox's bound is tight in the order of the tower
height for almost every labelled graph.
Almost all are cores \cite[Theorem~2]{BP}, and disjoint sets of
eight vertices give independent chances to induce $W$.

The proof also works when $F$ itself is triangle-free and
three-connected. All constants may now depend on $F$. By Menger's theorem
each nonedge has three internally disjoint paths. In
Lemma~\ref{paths} choose positive rational lengths of total one
on each of the first two paths with all internal partial sums
distinct. On the third walk use the fictitious half-step and
then unit steps back to the neighbour of $u$. Its internal
parameters $3,5,7,\ldots$ are distinct from the partial sums.
The final negative square in \eqref{var} has coefficient minus
the reciprocal of the walk length. Clear denominators using
a common multiple in place of ten. At each vertex choose three
neighbours for splitting. For transmission use all independent
triples, linked when they share two vertices.

To see connectivity of these triples, the complement of $F$
is connected, since otherwise $F$ is complete bipartite.
The complement on the nonneighbours of any vertex $v$ (excluding
$v$) is connected too. Otherwise these nonneighbours induce
a complete bipartite graph with sides $L,R$. Each neighbour
of $v$ touches at most one side, and both sides are touched
since $F$ is nonbipartite. Group the neighbours accordingly
as $N_L,N_R$, assigning any touching neither arbitrarily.
The classes $v,N_L,L,R,N_R$ map $F$ to a five-cycle, and
choosing an edge between $N_L,L$ and another between $R,N_R$
exhibits such a cycle in $F$. This contradicts the core property
and three-connectivity. Thus any two nonedges incident to $v$
are linked by a chain of independent triples through $v$. Connectivity
of the complement now gives the required overlap chains.

\paragraph{When do two exponentials suffice?}
If $F=K_3$, Ma and Xie \cite[Theorem~1.1]{MX} give
$1/\delta_H(\eps)\le 2^{2^{O_H(1/\eps)}}$. Indeed, a host far
from $H$-free is at least as far from $F$-free. A homomorphism
density $d$ for $F$ gives density at least $d^{O_H(1)}$ for
$H$. Replace each vertex of $F$ by as many independent twins as
its fibre requires. Each replacement by $s$ twins costs at most
an $s$th power by Jensen's inequality applied to the fraction of
valid extensions, and the blow-up contains $H$. Noninjective maps
cost at most $\binom{|V(H)|}{2}/n$ in density. If this exceeds
half the guaranteed density, counting one copy already gives a
fixed power of that density up to a constant. For example, adding
a vertex adjacent precisely to the ends of a rim edge of $W$
gives a graph with core $K_3$, even though it still contains
an induced $W$.

The local input of Ma and Xie also works on a cycle. We sketch
the extension from the companion note \cite{cycles}. It gives
\[
           1/\delta_{C_m}(\eps)\le 2^{2^{(1/\eps)^{O_m(1)}}}
\]
and hence the same form of bound for graphs with an odd cycle
as core. The key distinction is between the
two edges $xy,xz$ incident to a vertex $x$ and the pair $yz$,
which may be a diagonal. A \emph{load} is a nonnegative density
relative to uniform measure on a finite product. Its marginal on
a set of coordinates is the average over the others.
Of these three marginals, Lemma~6.3 of \cite{MX} requires
bounds only on the $xy,xz$ marginals. The $yz$ marginal can
be arbitrarily large.

For a load $M$ on transversal cycles in prescribed parts,
let $L$ be its marginal on $x,y,z$. The idea is to maximize
mass minus half the sum of the two squared marginal costs
(each divided by its edge weight), subject to $N_{yz}\le L_{yz}$
and $0\le N\le A L_{yz}$ on the allowed triples. The first-order
conditions and the Ma--Xie inequality bound the loss compared
with $L$ when $A$ is large enough. This replacement lifts to
\[
  M'(x,\mathbf s)=(\EE_x M(x,\mathbf s))\,
                    \frac{N(x,y,z)}{L_{yz}(y,z)},\qquad 0/0=0 ,
\]
where $\mathbf s$ comprises all other vertices. Its local marginal
is $N$ and every edge marginal away from $x$ can only decrease.
With $N\le A L_{yz}$, repeating at all but the ends of one edge
bounds the new density by $A^{m-2}$ times the original marginal
on that edge. This permits a variant of the weight iteration of \cite{MX}
to use a bounded density on cycles. The rectangle sampling
still works since fixing the other $m-2$ vertices leaves separate
conditions on the two ends of an edge.
The iteration takes $O_m(\log(1/\eps))$ rounds, each increasing
the logarithm of the rank bound by at most a fixed polynomial
in its previous value and $1/\eps$. The loss in the inner
exponent comes from this iteration. For ordinary copies one
starts from an edge-disjoint packing and retains a constant
fraction by randomly assigning the prescribed parts.

\paragraph{Why three neighbours are different.}
There is a direct obstruction to extending the local input of
Ma and Xie. We give it since it uses just Lemma~\ref{share},
independently of the tower construction. For $s$ neighbours
$\mathbf y=(y_1,\ldots,y_s)$ let $F(x,\mathbf y)$ be an indicator,
and let $r$ be the rank over $\mathbb F_3$ of the matrix with
rows indexed by $x$ and columns by $\mathbf y$, taken to be at
least one. Let $P_i(x,y_i),f(\mathbf y)$ take values in $[0,1]$.
Suppose for every $\mathbf y$ that
\[
 \pr_x\left(F=1,\ \sum_i P_i<f\right)\le 2^{-K}.
\]
For $s=2$, Ma and Xie \cite[Lemma~6.3, (24)--(25)]{MX} show,
on expanding their squares, that
\begin{equation}\label{load}
 \EE fL\le \frac12\sum_i\left(\EE P_i^2+\EE L_i^2\right)+\eta
\end{equation}
if $K\ge C\eta^{-6}(1+\log r)^2$, $0<\eta<1/4$, the two
neighbour sets have equal size, and $L$ is supported on $F=1$
with marginals $L_i$ on $x,y_i$ bounded by two.

For $s=3$ this fails even with fixed $\eta>0$, $K$ linear in
$n$ and $r$ polynomial in $n$, with every slice $F(x,\cdot)$
a Cartesian product. We use finite rational product
measures, equivalent to uniform ones by repeating points.
Take $x$ uniform in $\{-1,1\}^n$. In the reference law each
$y_i$ independently holds a word $h_i$ of $n$ independent
summands with the marginal law of Lemma~\ref{share}, replacing
values of magnitude above $n^2$ by zero. Fix a small constant
$\alpha>0$ and then a large constant $m$. List the coordinates
with $|h_{ij}|>\alpha n$, truncating to $m$ and padding with
address $1$. Give $y_i$ also $m$ independent fair signs.
Let $F_i(x,y_i)$ require these signs to be the bits of $x$ at
the listed addresses, and put $F=\prod_i F_i$. Each $F_i$ has
conditional probability $p=2^{-m}$ given $x,h_i$, even with
repeated addresses. There are at most $(2n)^{3m}$ column types.

Write $h_i^0$ for the word with the large entries zeroed. Put
\[
 P_i=F_i\left[\frac14\left(1-\frac{\ip x{h_i^0}}n\right)\right]_{[0,1]},
\]
where the brackets denote clipping. Set $f=7/8$ if no list
was truncated, $z=\sum_i h_i$ is a sign word, and the contribution
of all large entries, computed with the supplied signs, is at
least $3n/4$. Set $f=0$ otherwise. On $F=1$ with $f>0$ this
contribution is $\ip x{z-\sum_i h_i^0}$. Thus if
$\ip xz\le n/4$, the three unclipped scores sum to at least
$7/8$. Clipping preserves this lower bound, since any upper
clipping gives a score of one. For each fixed $\mathbf y$ the
exceptional probability is at most $\exp(-n/32)$ by Hoeffding's
inequality, so we may take $K=n/32$.

To form the load, sample $x$ and independently split each
$x_j$ by Lemma~\ref{share}. Apply the same cutoff at $n^2$
and supply the true listed bits. Before discarding samples the
density on each $x,y_i$ is exactly $F_i/p$, since the entire
word $h_i$ has its reference law given $x$. Discard whenever
$f=0$, without renormalizing, and multiply the surviving measure
by $p/4$. Its density $L$ has $L_i\le F_i/4$.

The discarded probability is below $1/100$ for suitable constants
and large $n$. Indeed the cutoff at $n^2$ affects a sample with
probability $O(1/n)$, and a list overflows with probability
$O(1/(\alpha m))$. Given $x$, each $\ip x{h_i^0}$ is centred
with variance $O(\alpha n^2)$ by the law in Lemma~\ref{share}.
Except with probability $O(\alpha)$ all three have magnitude at
most $n/12$, leaving at least $3n/4$ on the large entries when
the cutoff has no effect. Under the reference law the same second moment bound and
$\pr(F_i=1\mid x,h_i)=p$ give $\EE P_i^2\le p(1+O(\alpha))/16$,
since clipping can only reduce the square.
Consequently
\[
 \EE fL\ge .99\,\frac{7p}{32},\qquad
 \frac12\sum_i(\EE P_i^2+\EE L_i^2)\le \frac{3p}{16}+O(\alpha p).
\]
Taking $\alpha$ sufficiently small gives a contradiction to
\eqref{load} with $\eta=p/100$. Hence no fixed polynomial in $1/\eta$ and $1+\log r$ suffices
for the three-neighbour version. The example uses no constraints
between the neighbours. Can the three edges among them in $K_4$
be used to obtain a bound of fixed tower height?

\end{document}